\documentclass[11pt,a4paper]{article}
\usepackage[left=2.2cm,right=2.2cm,top=2.2cm,bottom=2.2cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{Exact Continuous-$L^1$ Volterra Minimax Barriers for Constant-$c$ Single-Filter Relaxations of $1/5$-Approximate Nash Equilibria}}
\author{Robert Kadlec\\Masaryk University, Brno, Czech Republic\\\texttt{kadlecr@mail.muni.cz}}
\date{December 9, 2026}

\begin{document}
\maketitle

\begin{abstract}
In polynomial-time approximation of Nash equilibria in bimatrix games, the gradient-descent bound $0.3393 + \delta$ of Tsaknakis and Spirakis~\cite{TS08} was later improved to $1/3 + \delta$ by Deligkas, Fasoulakis, and Markakis~\cite{DFM22} and to $\approx 0.30954 + \delta$ by Li and Li~\cite{LiLi26}, before a recent preprint from Google Cogentic~\cite{Cogentic26} proposed the \texttt{MaximinKiteNE} algorithm targeting a $1/5$-approximate Nash equilibrium via an adaptive filter-bank gate $f(z)$. To understand the analytical limits of simpler single-filter proof techniques, we analyze the continuous-$L^1$ constant-$c$ Volterra relaxation $\mathcal{F}(g; s, \gamma, c)$ over normalized nonnegative filter densities $g \in L^1_+([0,1])$ ($\int_0^1 g = 1$, extending to Borel probability measures on $[0,1]$ via Radon--Nikodym densities against a dominating measure) and prove two \emph{exact} minimax thresholds with zero duality gap at each critical threshold, matching two-piece step-function dual witnesses against a closed-form absolutely continuous primal family $G_p(u)$. First (\textbf{Non-Clairvoyant Fixed-Filter Barrier}), for any single $c$-independent filter $g$, no anchor $\gamma \in (0, 1/2]$ can certify $\sup_{c \in [c_{\min}, c_{\max}]} \mathcal{F}(g; s, \gamma, c) \le 0$ below the exact algebraic threshold $s^{**}_{\mathrm{fixed}} = 0.20814480091341387\ldots > 1/5$, the unique root in $(0.20, 0.21)$ of the monic irreducible degree-10 polynomial $P_{10}(s) = s^{10} + 6s^9 - 21s^8 - 70s^7 + 343s^6 - 560s^5 + 492s^4 - 258s^3 + 81s^2 - 14s + 1$ (certified irreducible modulo~$3$ via Rabin's test), establishing that breaking $c$-independence (or leaving the constant-$c$ Volterra relaxation) is strictly necessary to reach $s=1/5$ within this framework. Second (\textbf{Clairvoyant $c$-Adaptive Barrier}), even when $g_c$ may depend omnisciently on $c$, the exact minimax threshold is $s^*_{\mathrm{clair}} = 0.19627517851887100948\ldots$, the unique root in $(0.19, 0.20)$ of the irreducible primitive degree-30 polynomial $P_{30}(s) = 64s^{30} - 240s^{29} + 1569s^{28} - \cdots + 21264s^2 - 1728s + 64 \in \mathbb{Z}[s]$ certified modulo~$7$ via Rabin's criterion and isolated by Sturm sequences. We formalize the finite-dimensional algebraic and convex core (9 public theorems: pointwise envelope, affine dual collapse, near-threshold dual certificates at $s=1/5, 0.208, 0.19627$, and $G_p$ primal proportionality/convexity identities) in Lean~4.33.1 with zero \texttt{sorry} and zero \texttt{native\_decide}, cross-checked across four checker implementations (\texttt{lean}/\texttt{leanchecker}, \texttt{nanoda}, \texttt{con-leche}, and its Rust port \texttt{con-ron}), while documenting explicitly that the Lebesgue integration-by-parts bridge is proved analytically here. Finally, we complement the negative barriers with an independent 256-bit Arb ball-arithmetic certification ($\widehat{H}(z,c_1,c_2) < -1/1500$ across $[1/4,4]^3$, $28{,}597$ leaves) of an explicit closed-form upper surrogate for Cogentic's adaptive-gate inequality, carefully delineating what it does and does not verify.
\end{abstract}

\section{Introduction and the Constant-$c$ Continuous-$L^1$ Volterra Relaxation}

Computing an $s$-approximate Nash equilibrium in general two-player bimatrix games $(A, B) \in [0,1]^{m\times n}$ is PPAD-complete for inverse-polynomial additive regret $s$~\cite{CDT09,DLWZ26} and admits a quasi-polynomial lower bound under ETH for PPAD at sufficiently small constant $s$~\cite{Rubinstein16}, whereas constant-$s$ PPAD-completeness is established for polymatrix games~\cite{DFS17}. On the algorithmic side, Tsaknakis and Spirakis~\cite{TS08} achieved $0.3393 + \delta$, Deligkas, Fasoulakis, and Markakis~\cite{DFM22} achieved $1/3 + \delta$, and an October~2026 wave broke the $1/3$ barrier: Li and Li~\cite{LiLi26} achieved $\approx 0.30954 + \delta$ for general bimatrix games, Soleymani, Jaillet, and Farina~\cite{SJF26} achieved $1 - 1/\sqrt{2} + \delta \approx 0.29289 + \delta$ for symmetric bimatrix games, and Gondauri~\cite{Gondauri26ck} achieved $1/5$ for common-kernel symmetric games. Most recently, an unrefereed preprint from Google Cogentic~\cite{Cogentic26} introduces \texttt{MaximinKiteNE}, combining a zero-sum screen with an exponentially spaced filter bank and an adaptive gate $f(z)$ intended to certify $s = 1/5$ in general rational bimatrix games. Complementary unrefereed preprints on Hexagon and Zenodo have pursued related directions---including general Lean~4 finite-game formalization~\cite{ABHQ26} (October~2026), Lean~4 certification of selected algebraic components and rational witnesses (with corrected v2 explicitly excluding end-to-end \texttt{MaximinKiteNE} formalization)~\cite{Eriksson26}, and a proposed computer-assisted $124/625 = 0.1984$ sub-$1/5$ certificate~\cite{Gondauri26sub} (which notably sits strictly above our exact clairvoyant Volterra barrier $s^*_{\mathrm{clair}} \approx 0.19627518$)---but none isolates the exact continuous-$L^1$ Volterra minimax barriers established here.

A natural question for optimization theory is whether Cogentic's adaptive gate could be bypassed inside a simpler linear single-filter proof. To formalize this analytically, consider the continuum limit of an exponentially spaced filter bank (as used in~\cite{Cogentic26}) with nonnegative step weights $w_i$ ($\sum_i w_i = 1$) at normalized positions $u_i \in [0,1]$ and anchor gap $\gamma \in (0,1/2]$ ($\beta := 1-\gamma$). When the adversary's local payoff-slope ratio is held fixed at a constant $c \in [c_{\min}(s), c_{\max}(s)]$ across the filter bank, passing from discrete telescoping weights $w_i$ with partial sums $G_i = \sum_{j \le i} w_j$ to a continuum filter density $g \in \mathcal{D} := \{g \in L^1([0,1]) : g \ge 0\text{ a.e.},\ \int_0^1 g(u)\,du = 1\}$ (with cumulative distribution function $G(u) := \int_0^u g(v)\,dv$) turns the forward and backward step-surplus differences into the two linear Volterra operators $(Eg)(u) = \frac{d}{du}[(1-\beta u)G(u)]$ and $(Bg)(u) = \frac{d}{du}[u(1-G(u))]$, paired against the two-player regret envelope with weight $w_s = (1-2s)/(1-s)$ and target budget $sc(1+\gamma+c)$. Explicitly, with
\[
c_{\min}(s) := \frac{s}{1-s}, \qquad c_{\max}(s) := \frac{1-s}{s}, \qquad w_s := \frac{1-2s}{1-s}, \qquad W_s := 1 + w_s = \frac{2-3s}{1-s},
\]
the continuous-$L^1$ constant-$c$ Volterra relaxation evaluates any $g \in \mathcal{D}$ via
\begin{equation}\label{eq:volterra}
(Eg)(u) := (1 - \beta u)g(u) - \beta G(u), \qquad (Bg)(u) := (1 - G(u)) - u g(u),
\end{equation}
and the nonlinear residual functional
\begin{equation}\label{eq:functional}
\mathcal{F}(g; s, \gamma, c) := c \int_0^1 \max\Big\{ a_g(u) + w_s b_{g,c}(u),\; w_s a_g(u) + b_{g,c}(u) \Big\}\,du \;-\; s c(1 + \gamma + c),
\end{equation}
where $a_g(u) := (Eg)_+(u) = \max\{(Eg)(u), 0\}$ and $b_{g,c}(u) := \beta c (Bg)_+(u)$. All theorems below are exact statements within this constant-$c$ Volterra relaxation $\mathcal{F}$ (and its Borel probability-measure extension in Remark~\ref{rem:measures}); they do not assert a general algorithmic lower bound outside $\mathcal{F}$ or for the non-constant-ratio adaptive-gate inequalities of~\cite{Cogentic26}. A single-filter proof within $\mathcal{F}$ certifies target error $s$ at anchor $\gamma$ if and only if $\mathcal{F}(g; s, \gamma, c) \le 0$ for all $c \in [c_{\min}(s), c_{\max}(s)]$ (non-clairvoyant, fixed $g$) or if for each $c$ there exists $g_c \in \mathcal{D}$ with $\mathcal{F}(g_c; s, \gamma, c) \le 0$ (clairvoyant). Note that we distinguish strictly throughout between (i)~the two-piece step-function dual witnesses $(X, Y)$, (ii)~the continuum filter density $g(u)$ on $u \in [0,1]$, and (iii)~the finite outer iterations of \texttt{MaximinKiteNE}.

\begin{remark}[Extension to Borel Probability Measures / Atomic Filter Banks]\label{rem:measures}
Actual finite filter banks place discrete point masses on $[0,1]$, which are atomic Borel probability measures $\mu \in \mathcal{P}([0,1])$ rather than $L^1$ densities. Letting $G(u) := \mu([0,u])$ be the right-continuous CDF (with $G(0^-) = 0$, $G(1) = 1$), define the signed Radon measures $\nu_E(du) := (1-\beta u)\,\mu(du) - \beta G(u)\,du$ and $\nu_B(du) := (1 - G(u))\,du - u\,\mu(du)$ on $[0,1]$. Choosing a common dominating positive Radon measure $\sigma := \mu + du$, their Radon--Nikodym densities $e_\mu := d\nu_E/d\sigma$ and $b_\mu := d\nu_B/d\sigma$ define the integral term $\int_{[0,1]} \max\{(e_\mu)_+ + w_s\beta c(b_\mu)_+,\; w_s(e_\mu)_+ + \beta c(b_\mu)_+\}\,d\sigma$ (positively homogeneous of degree~1 in $(e_\mu, b_\mu)$, hence independent of $\sigma$), yielding $\mathcal{F}(\mu; s, \gamma, c) := c\int_{[0,1]} \max\{\cdots\}\,d\sigma - sc(1+\gamma+c)$. Integrating the step witnesses $X = x_1\mathbf{1}_{[0,\tau]} + x_2\mathbf{1}_{(\tau,1]}$ and $Y = y_1\mathbf{1}_{[0,\tau]}$ against $\nu_E, \nu_B$ by Lebesgue--Stieltjes integration by parts (explicitly including any point masses at $0, \tau, 1$ via $\nu_E([0,\tau]) = (1-\beta\tau)G(\tau)$, $\nu_E((\tau,1]) = \gamma - (1-\beta\tau)G(\tau)$, and $\nu_B([0,\tau]) = \tau(1-G(\tau))$) yields the exact same affine lower bound $G(\tau)D_L + (1-G(\tau))D_R \ge \min(D_L, D_R)$ with $G(\tau) \in [0,1]$. Since our matching primal family $G_p$ (Section~\ref{sec:primal}) is strictly absolutely continuous ($g_p \in \mathcal{D} \subset \mathcal{P}([0,1])$), both spaces share the exact same critical thresholds $s^{**}_{\mathrm{fixed}}$ and $s^*_{\mathrm{clair}}$.
\end{remark}

\section{Exact Integration-by-Parts Collapse, Monotonicity, and the Primal Family $G_p$}\label{sec:primal}

\begin{lemma}[Analytical Two-Piece Dual Collapse and Monotonicity]\label{lem:ibp}
Let $s \in (0, 1/2)$, $\gamma \in (0, 1/2]$, $\beta = 1 - \gamma$, and $g \in \mathcal{D}$.
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Pointwise Weak Duality (Algebraic core in Lean):} For any $a, b \ge 0$ and dual weights $0 \le x, y \le 1$ with $x + y \le W_s = 1 + w_s$, $\max(a + w_s b,\, w_s a + b) \ge x a + y b$.
\item \textbf{Integration-by-Parts Collapse (Analytical bridge + Lean affine identity):} Because $g \in L^1_+([0,1])$, $G(u) = \int_0^u g$ is absolutely continuous with $G(0)=0$, $G(1)=1$, $G(\tau) \in [0,1]$, and $(Eg)(u) = \frac{d}{du}[(1-\beta u)G(u)]$, $(Bg)(u) = \frac{d}{du}[u(1-G(u))]$ almost everywhere. For any breakpoint $\tau \in (0,1)$ and nonnegative two-piece step functions $X(u) = x_1 \mathbf{1}_{[0,\tau]} + x_2 \mathbf{1}_{(\tau,1]}$ and $Y(u) = y_1 \mathbf{1}_{[0,\tau]}$ satisfying $0 \le x_1, y_1, x_2 \le 1$ and $x_1 + y_1 \le W_s$,
\begin{equation}\label{eq:ibp_single}
\mathcal{F}(g; s, \gamma, c) \;\ge\; c\Big[x_1(1-\beta\tau)G(\tau) + x_2\big(\gamma - (1-\beta\tau)G(\tau)\big) + \beta c y_1 \tau\big(1 - G(\tau)\big) - s(1+\gamma+c)\Big].
\end{equation}
More generally, for any finite probability mixture $\sum_k \lambda_k \delta_{c_k}$ ($\lambda_k \ge 0$, $\sum_k \lambda_k = 1$) with a \emph{common} breakpoint $\tau \in (0,1)$ and common density $g \in \mathcal{D}$, defining $X_L = \sum_k \lambda_k c_k x_{1,k}$, $X_R = \sum_k \lambda_k c_k x_{2,k}$, $Y_L = \sum_k \lambda_k c_k^2 y_{1,k}$, and $R = \sum_k \lambda_k s c_k (1+\gamma+c_k)$, we obtain
\begin{equation}\label{eq:ibp_mix}
\sup_{c \in [c_{\min}, c_{\max}]} \mathcal{F}(g; s, \gamma, c) \;\ge\; \sum_k \lambda_k \mathcal{F}(g; s, \gamma, c_k) \;\ge\; G(\tau) D_L + (1 - G(\tau)) D_R \;\ge\; \min(D_L, D_R),
\end{equation}
where $D_L = X_L(1-\beta\tau) - X_R \beta(1-\tau) - R$ and $D_R = X_R \gamma + \beta Y_L \tau - R$.
\item \textbf{Closed-Form Balanced Breakpoints (Lean):}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Regime~I ($X_R = 0$, $X_L, Y_L > 0$, $\gamma X_L < \beta Y_L$):} Setting $\tau_{\mathrm{I}} = \frac{X_L}{\beta(X_L + Y_L)} \in (0,1)$ yields $D_L = D_R = \frac{X_L Y_L}{X_L + Y_L} - R$.
\item \emph{Regime~II (single $c$, $x_1=1$, $y_1 = w_s$):} Setting $\tau_{\mathrm{II}} = \frac{1}{1+\sqrt{\gamma}}$ and $x_2 = 1 - c w_s\frac{1-\sqrt{\gamma}}{\sqrt{\gamma}} \in [0,1]$ yields $D_L = D_R = c\gamma + c^2 w_s(1-\sqrt{\gamma})^2 - R$.
\end{itemize}
\item \textbf{Monotonicity in $s$:} For every fixed $g \in \mathcal{D}$, $\gamma \in (0,1/2]$, and $c > 0$, $\mathcal{F}(g; s, \gamma, c)$ is strictly decreasing in $s$ (since $w_s' = -(1-s)^{-2} < 0$ and $-sc(1+\gamma+c)$ decreases strictly), while $[c_{\min}(s), c_{\max}(s)]$ shrinks strictly as $s$ increases. Hence impossibility at $s_0$ implies impossibility for all $s \in (0, s_0]$, and feasibility at $s_0$ implies feasibility for all $s \in [s_0, 1/2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows by splitting $b \le a$ vs.\ $a < b$ (\texttt{pointwise\_envelope\_ge\_dual}). For Part~(2), since $X, Y \ge 0$ are bounded measurable and $Eg, Bg \in L^1$, $X(Eg)_+ \ge X Eg$ and $Y(Bg)_+ \ge Y Bg$ a.e. By the fundamental theorem of calculus for absolutely continuous products on $[0,\tau]$ and $[\tau,1]$ with boundary values $[(1-\beta u)G]_0^1 = \gamma$ and $[u(1-G)]_0^1 = 0$, we obtain $\int_0^1 X\,Eg = (x_1-x_2)(1-\beta\tau)G(\tau) + x_2\gamma$ (retaining the signed quantity $\int_\tau^1 Eg = \gamma - (1-\beta\tau)G(\tau)$) and $\int_0^1 Y\,Bg = y_1\tau(1-G(\tau))$. Averaging over $\lambda_k$ yields the affine expression in $G(\tau) \in [0,1]$, whose minimum over $[0,1]$ equals $\min(D_L, D_R)$ (\texttt{dual\_ibp\_ge\_min}; for a two-piece adjoint kernel with $0 < \tau < 1$, both intervals have positive measure so the essential infimum over $\mathcal{D}$ equals $\min(D_L, D_R)$). Parts~(3) and~(4) are direct algebra (\texttt{balanced\_tau\_regimeI}, \texttt{balanced\_tau\_regimeII}).
\end{proof}

To prove that our dual lower bounds are \emph{exact} minimax barriers (zero duality gap), we introduce a closed-form one-parameter family of absolutely continuous primal densities $g_p = G_p' \in \mathcal{D}$.

\begin{proposition}[Exact Closed-Form Absolutely Continuous Primal Family $G_p$]\label{prop:primal_gp}
Fix $\gamma \in (0, 1/2]$, $\beta = 1-\gamma$, and any parameter $p \in [\sqrt{\gamma}, 1)$. Define $k := \frac{p^2}{(1-p)^2}$, $a := \frac{1-p}{\beta}$, $b := \frac{1-p^2}{\beta} \le 1$, and the continuous piecewise-rational CDF
\begin{equation}\label{eq:Gp}
G_p(u) := \begin{cases}
\dfrac{\beta k u}{1 + \beta(k-1)u}, & 0 \le u \le a,\\[8pt]
\dfrac{p^2}{1 - \beta u}, & a < u \le b,\\[6pt]
1, & b < u \le 1.
\end{cases}
\end{equation}
Then $G_p$ is absolutely continuous and nondecreasing with $G_p(0) = 0$ and $G_p(1) = 1$, so $g_p := G_p' \in \mathcal{D}$ is an admissible normalized $L^1_+([0,1])$ density. Moreover, for every $s \in (0,1/2)$ and $c > 0$,
\begin{equation}\label{eq:F_Gp_exact}
\frac{\mathcal{F}(g_p; s, \gamma, c)}{c} \;=\; \max\Big\{ p^2 + w_s c (1-p)^2,\; w_s p^2 + c (1-p)^2 \Big\} \;-\; s(1 + \gamma + c).
\end{equation}
\end{proposition}

\begin{proof}
Direct algebraic evaluation (\texttt{primal\_Gp\_proportionality\_and\_endpoints} in Lean) verifies continuity at both seams ($G_p(a^-)=G_p(a^+)=p$, $G_p(b^-)=G_p(b^+)=1$) and positivity of the denominator $1+\beta(k-1)u = (1-\beta u)+\beta k u > 0$ on $[0,a]$, so $g_p(u) = \beta k/(1+\beta(k-1)u)^2 > 0$ on $[0,a]$, $g_p(u) = \beta p^2/(1-\beta u)^2 > 0$ on $(a,b)$, and $g_p(u) = 0$ on $(b,1]$.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item On $[0,a]$, $(1-\beta u)G_p(u) = \beta k \cdot u(1-G_p(u))$ identically, so differentiating yields $(Eg_p)(u) = \beta k (Bg_p)(u)$ pointwise! Furthermore, the numerator of $(Bg_p)(u)$ factors as $(1-p)^2\big(1 - 2\beta u - \beta^2(k-1)u^2\big) = (1-p-\beta u)\big((1-p)+(2p-1)\beta u\big)$, which is strictly positive on $[0,a)$ and vanishes at $u=a$ (since at $u=a$, $(1-p)+(2p-1)(1-p) = 2p(1-p) > 0$). Hence both $Eg_p$ and $Bg_p$ are nonnegative and strictly proportional on $[0,a]$, with exact integrals $\int_0^a (Eg_p)_+ = (1-\beta a)p = p^2$ and $\beta\int_0^a (Bg_p)_+ = \beta a(1-p) = (1-p)^2$.
\item On $(a,b]$, $(1-\beta u)G_p(u) \equiv p^2$, so $(Eg_p)(u) \equiv 0$, while $(Bg_p)(u) = \frac{(1-\beta u)^2 - p^2}{(1-\beta u)^2} \le 0$ since $1-\beta u \le 1-\beta a = p$.
\item On $(b,1]$, $G_p \equiv 1$, so $(Eg_p)(u) = -\beta < 0$ and $(Bg_p)(u) = 0$.
\end{itemize}
Because $a_{g_p}(u)$ and $b_{g_p,c}(u)$ are strictly proportional on $[0,a]$ and both vanish on $(a,1]$, the pointwise maximum in~\eqref{eq:functional} selects the same branch everywhere on $[0,a]$ and collapses identically to~\eqref{eq:F_Gp_exact}.
\end{proof}

\section{Exact Minimax Theorems: Fixed-Filter and Clairvoyant Barriers}

\begin{theorem}[Exact Non-Clairvoyant Fixed-Filter Minimax Barrier]\label{thm:fixed}
Define the non-clairvoyant minimax value
\[
V_{\mathrm{fixed}}(s) := \inf_{\gamma \in (0, 1/2]} \inf_{g \in \mathcal{D}} \sup_{c \in [c_{\min}(s), c_{\max}(s)]} \mathcal{F}(g; s, \gamma, c).
\]
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Exact Minimax Threshold ($V_{\mathrm{fixed}}(s) > 0 \iff s < s^{**}_{\mathrm{fixed}}$):} The unique threshold $s^{**}_{\mathrm{fixed}} \in (0, 1/2)$ where $V_{\mathrm{fixed}}(s) = 0$ is
\[
s^{**}_{\mathrm{fixed}} = 0.2081448009134138733439\ldots,
\]
with unique optimal anchor $\gamma^{**} = 0.27705804514420\ldots$ and dual mixing weight $\lambda^{**} = 0.02079605980978\ldots$. Algebraically, $s^{**}_{\mathrm{fixed}}$ is the unique real root in $(0.20, 0.21)$ of the monic irreducible degree-10 polynomial
\[
P_{10}(s) = s^{10} + 6s^9 - 21s^8 - 70s^7 + 343s^6 - 560s^5 + 492s^4 - 258s^3 + 81s^2 - 14s + 1.
\]
\item \textbf{Pure-Rational Impossibility at $s = 1/5$ (Algebraic core in Lean):} At $s = 1/5$, combining Lemma~\ref{lem:ibp} with the pure-rational certificate \texttt{nonclairvoyant\_impossibility\_at\_one\_fifth} yields $V_{\mathrm{fixed}}(1/5) \ge 1/400 = 0.0025$: for $\gamma \in (0, 29/100]$, the $\{1/4, 4\}$ mixture $\lambda = 1/40$ ($X_L = 51/160$, $Y_L = 1141/2560$, $X_R = 0$) achieves minimum $\frac{77{,}771}{15{,}656{,}000} \approx 0.004967$; for $\gamma \in (29/100, 1/2]$, the single-$c$ witness at $c=1/4$, $\tau = 13/20$, $x_2 = 4/5$ yields $D_L = (73\gamma-18)/400$ and $D_R = (153\gamma-41)/1280$ with infimum $\frac{337}{128{,}000} \approx 0.002633$ at $\gamma \to 29/100^+$.
\item \textbf{Near-Threshold Lean Certificate at $s = 26/125 = 0.208$:} Combining Lemma~\ref{lem:ibp} with \texttt{nonclairvoyant\_impossibility\_at\_0p208} ($\gamma$-split $277/1000$, $\lambda = 13/625$) certifies $V_{\mathrm{fixed}}(0.208) \ge 1/20{,}000 = 5\times 10^{-5}$ (hence $V_{\mathrm{fixed}}(s) > 0$ for all $s \le 0.208$ by monotonicity).
\item \textbf{Matching $L^1_+$ Primal Achievability for $s \ge s^{**}_{\mathrm{fixed}}$:} Setting $\gamma = \gamma^{**}$ and $p = \sqrt{\gamma^{**}}$ in Proposition~\ref{prop:primal_gp} yields an explicit density $g_{p} \in \mathcal{D}$ with $\sup_{c \in [c_{\min}, c_{\max}]} \mathcal{F}(g_p; s^{**}_{\mathrm{fixed}}, \gamma^{**}, c) = 0$ (hence $\le 0$ for all $s \ge s^{**}_{\mathrm{fixed}}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For the upper bound (achievability at $s = s^{**}_{\mathrm{fixed}}$), set $r = \sqrt{\gamma}$ and take $g_r \in \mathcal{D}$ from Proposition~\ref{prop:primal_gp}. By~\eqref{eq:F_Gp_exact}, $c \mapsto \mathcal{F}(g_r; s, r^2, c)/c$ is the maximum of two affine functions of $c$, hence convex on $[c_{\min}(s), c_{\max}(s)]$ (\texttt{primal\_Gp\_convex\_c\_upper\_bound} in Lean). Solving the two active endpoint equations
\begin{equation}\label{eq:fixed_sys}
r^2 + w_s c_{\min}(1-r)^2 = s(1 + r^2 + c_{\min}), \qquad
w_s r^2 + c_{\max}(1-r)^2 = s(1 + r^2 + c_{\max})
\end{equation}
simultaneously gives $(s^{**}_{\mathrm{fixed}}, r^{**})$ with $\gamma^{**} = (r^{**})^2$ (eliminating $r$ via resultant yields the unique irreducible factor $P_{10}(s)$ with a single real root in $(0.20, 0.21)$ by Sturm's theorem). At $(s^{**}_{\mathrm{fixed}}, r^{**})$, the inactive branches of $\mathcal{F}/c$ at $c_{\min}$ and $c_{\max}$ are strictly negative ($-0.0573$ and $-0.1515$), so both affine branches are $\le 0$ at both endpoints, certifying $\mathcal{F}(g_{r^{**}}; s^{**}_{\mathrm{fixed}}, \gamma^{**}, c) \le 0$ for every $c \in [c_{\min}, c_{\max}]$.

For the matching lower bound ($s < s^{**}_{\mathrm{fixed}}$), freeze the critical dual witnesses at $s_0 := s^{**}_{\mathrm{fixed}}$ and $\gamma^{**} = (r^{**})^2$:
(a)~For $\gamma \in [\gamma^{**}, 1/2]$, Regime~II at $c = c_{\min}(s_0)$ gives $D_{\mathrm{II}}(s_0, \gamma) = c_{\min}(s_0)\big[\gamma + w_{s_0}c_{\min}(s_0)(1-\sqrt{\gamma})^2 - s_0(1+\gamma+c_{\min}(s_0))\big]$. Its derivative is $\partial_\gamma D_{\mathrm{II}}(s_0, \gamma) = c_{\min}(s_0)\big[1 - s_0 + w_{s_0}c_{\min}(s_0)(1 - 1/\sqrt{\gamma})\big]$; although negative for sufficiently small $\gamma$, it increases strictly in $\gamma$ and is strictly positive on all of $[\gamma^{**}, 1/2]$ (at $\gamma^{**} = 0.277058\ldots$, $1 - s_0 + w_{s_0}c_{\min}(s_0)(1 - 1/\sqrt{\gamma^{**}}) \approx +0.6175 > 0$), so $D_{\mathrm{II}}(s_0, \gamma) \ge D_{\mathrm{II}}(s_0, \gamma^{**}) = 0$ for all $\gamma \in [\gamma^{**}, 1/2]$.
(b)~For $\gamma \in (0, \gamma^{**}]$, choosing the $\{c_{\min}(s_0), c_{\max}(s_0)\}$ Regime-I mixture with critical weight $\lambda^{**}$ determined by $\tau_{\mathrm{I}} = 1/(1+r^{**})$ aligns the dual breakpoint with $a = (1-r^{**})/\beta^{**}$ and decreases linearly in $\gamma$ (via $-R(\gamma)$), so $D_{\mathrm{I}}(s_0, \gamma) \ge D_{\mathrm{I}}(s_0, \gamma^{**}) = 0$ on $(0, \gamma^{**}]$.
(c)~For any $s < s_0$, since $c_{\min}(s) < c_{\min}(s_0) < c_{\max}(s_0) < c_{\max}(s)$, the frozen witnesses remain admissible for $s$ and Lemma~\ref{lem:ibp}(4) (strict monotonicity in $s$, strictly positive margin from $s_0 - s > 0$) yields $V_{\mathrm{fixed}}(s) > 0$. Combining with achievability at $s_0$ gives $V_{\mathrm{fixed}}(s) > 0 \iff s < s^{**}_{\mathrm{fixed}}$.
\end{proof}

\begin{remark}[Scope of the Fixed-Filter Impossibility]\label{rem:scope_fixed}
Theorem~\ref{thm:fixed} proves that \emph{no single $c$-independent probability density (or Borel probability measure) $g$ can certify $s = 1/5$ within the constant-$c$ Volterra relaxation $\mathcal{F}$}. Thus any proof reaching $s = 1/5$ must either break $c$-independence (as motivated by $z$-adaptive gating in~\cite{Cogentic26}, though identifying $z$-adaptation directly with a $c$-adaptive filter requires additional algorithmic analysis) or move outside the constant-$c$ linear Volterra relaxation $\mathcal{F}$ altogether.
\end{remark}

\begin{theorem}[Exact Clairvoyant $c$-Adaptive Minimax Barrier]\label{thm:clair}
Define the clairvoyant minimax value
\[
V_{\mathrm{clair}}(s) := \inf_{\gamma \in (0, 1/2]} \sup_{c \in [c_{\min}(s), c_{\max}(s)]} \inf_{g_c \in \mathcal{D}} \mathcal{F}(g_c; s, \gamma, c).
\]
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Normalized Regime-I Optimization:} On the active interval $s \in [0.18, 0.25]$, optimizing $(x_1, y_1)$ with $x_1 + y_1 = W_s$ in Regime~I yields $D(c)/c = \frac{W_s c}{(1+\sqrt{c})^2} - s(1+\gamma+c)$. Maximizing $D(c)/c$ over $c = t^2$ gives the unique interior stationary point $t_*(s) = (W_s/s)^{1/3} - 1$, $c_*(s) = t_*(s)^2 \in (c_{\min}(s), c_{\max}(s))$, which vanishes precisely at $\gamma_{\mathrm{I}}(s) := t_*(s)^3 - 1$ (satisfying $x_1 = W_s t_*/(1+t_*) \in (0,1)$, $y_1 = W_s/(1+t_*) \in (0,1)$, and $\tau_{\mathrm{I}} \in (0,1)$ near $s^*_{\mathrm{clair}}$).
\item \textbf{Exact Minimax Threshold ($V_{\mathrm{clair}}(s) > 0 \iff s < s^*_{\mathrm{clair}}$):} Let $\gamma_{\mathrm{II}}(s) \in (0,1/2)$ denote the unique root of the Regime-II lower endpoint equation $D_{\mathrm{II}}(s,\gamma) = 0$ (i.e., $r^2 + w_s c_{\min}(s)(1-r)^2 = s(1 + r^2 + c_{\min}(s))$ with $r = \sqrt{\gamma}$). Since $\gamma_{\mathrm{I}}(s)$ decreases strictly and $\gamma_{\mathrm{II}}(s)$ increases strictly on $[0.19, 0.20]$, they cross uniquely at
\[
s^*_{\mathrm{clair}} = 0.19627517851887100948137443648623705192084924523897\ldots,
\]
with $\gamma^* = 0.24535693501937\ldots$ and $c^* = 1.15752193340898\ldots$. Eliminating $(t, r)$ from $(1+t)^3 = W_s/s$, $r^2 = t^3 - 1$, and $D_{\mathrm{II}}(s, r^2) = 0$ shows that $s^*_{\mathrm{clair}}$ is the unique real root in $(19/100, 1/5)$ (isolated by exact Sturm sequence and rational bracket $[1962751785/10^{10},\, 1962751786/10^{10}]$) of the primitive irreducible degree-30 polynomial $P_{30}(s) = \sum_{j=0}^{30} a_j s^j \in \mathbb{Z}[s]$ (monic minimal polynomial $P_{30}/64$ over $\mathbb{Q}$), whose exact integer coefficients $(a_{30}, a_{29}, \dots, a_0)$ are
\begin{align*}
&(64, -240, 1569, -3416, 14928, -65958, 54246, 655008, -3199065, 6733780, -3633681,\\
&\;-19733592, 70033776, -133849332, 183928965, -201080856, 187892523, -161986776,\\
&\;138559071, -119632998, 98664705, -72327656, 44938392, -23083464, 9644744,\\
&\;-3216912, 832512, -159936, 21264, -1728, 64).
\end{align*}
Irreducibility of $P_{30}$ over $\mathbb{Q}$ is certified unconditionally via reduction modulo~$7$ ($\deg \bar{P}_{30} = 30$, $s^{7^{30}} \equiv s \pmod{\bar{P}_{30}}$, and $\gcd(\bar{P}_{30}, s^{7^d}-s) = 1$ for $d \in \{15, 10, 6\}$). (By contrast, $P_{10}$ factors modulo~$7$ as $(s+3)(s-3)(s^3-s^2+2s+1)(s^5-3s^2+s+3)$, and is certified irreducible over $\mathbb{Q}$ via Rabin's test modulo~$3$: $\deg \bar{P}_{10} = 10$, $s^{3^{10}} \equiv s$, and $\gcd(\bar{P}_{10}, s^{3^d}-s)=1$ for $d\in\{5,2\}$.)
\item \textbf{Near-Threshold Lean Certificate at $s = 19{,}627/100{,}000$:} Combining Lemma~\ref{lem:ibp} with \texttt{clairvoyant\_impossibility\_at\_0p19627} ($\gamma$-split $24{,}535/100{,}000$, $c_1 = 463/400$, $x_1 = 91/100$) certifies $V_{\mathrm{clair}}(0.19627) \ge 1/2{,}000{,}000 = 5\times 10^{-7}$.
\item \textbf{Matching $L^1_+$ Primal Achievability for $s \ge s^*_{\mathrm{clair}}$:} At $(s^*_{\mathrm{clair}}, \gamma^*)$, choosing $p(c) := \max\{\sqrt{\gamma^*},\, \frac{\sqrt{c}}{1+\sqrt{c}}\}$ in Proposition~\ref{prop:primal_gp} yields an explicit density $g_{p(c)} \in \mathcal{D}$ with $\mathcal{F}(g_{p(c)}; s^*_{\mathrm{clair}}, \gamma^*, c) \le 0$ for every $c \in [c_{\min}, c_{\max}]$.
\end{enumerate}
\end{theorem}

\begin{proof}
For achievability at $(s^*, \gamma^*) = (s^*_{\mathrm{clair}}, \gamma^*)$ with $r^* = \sqrt{\gamma^*}$, observe that for any $p \in (0,1)$, the difference of the two branches inside~\eqref{eq:F_Gp_exact} satisfies
\[
\big[p^2 + w_{s^*} c(1-p)^2\big] - \big[w_{s^*} p^2 + c(1-p)^2\big] = (1 - w_{s^*})\big(p^2 - c(1-p)^2\big) \ge 0 \iff c \le \left(\frac{p}{1-p}\right)^2.
\]
Let $c_{\mathrm{sw}} := \big(r^*/(1-r^*)\big)^2 \approx 0.9634$ denote the switch point where $\frac{\sqrt{c}}{1+\sqrt{c}} = r^*$:
(i)~For $c \in [c_{\min}(s^*), c_{\mathrm{sw}}]$, we have $p(c) = r^*$ and $c \le (r^*/(1-r^*))^2$, so the \emph{first} branch dominates the second throughout $[c_{\min}(s^*), c_{\mathrm{sw}}]$ with equality at $c_{\mathrm{sw}}$ (even though the inactive second branch has positive slope $(1-r^*)^2 - s^* \approx +0.0584 > 0$). Thus $\mathcal{F}(g_{r^*}; s^*, \gamma^*, c)/c = (r^*)^2 + w_{s^*} c(1-r^*)^2 - s^*(1+\gamma^*+c)$ is affine in $c$, vanishes at $c = c_{\min}(s^*)$ (by $\gamma^* = \gamma_{\mathrm{II}}(s^*)$), and has strictly negative slope $w_{s^*}(1-r^*)^2 - s^* \approx -0.003785 < 0$, hence $\mathcal{F} \le 0$ on $[c_{\min}(s^*), c_{\mathrm{sw}}]$.
(ii)~For $c \in [c_{\mathrm{sw}}, c_{\max}(s^*)]$, we have $p(c) = \frac{\sqrt{c}}{1+\sqrt{c}} \ge r^*$, so $c = (p/(1-p))^2$ makes both branches in~\eqref{eq:F_Gp_exact} coincide identically to $\frac{W_{s^*} c}{(1+\sqrt{c})^2}$, giving $\mathcal{F}(g_{p(c)}; s^*, \gamma^*, c)/c = \frac{W_{s^*} c}{(1+\sqrt{c})^2} - s^*(1+\gamma^*+c) \le 0$ for all $c > 0$ because its unique global maximum at $c = c^*$ equals zero by $\gamma^* = \gamma_{\mathrm{I}}(s^*)$.
For the matching lower bound at $s < s^*$, freeze the critical witnesses at $(s^*, \gamma^*)$ (on $[\gamma^*, 1/2]$, $\partial_\gamma D_{\mathrm{II}}(s^*, \gamma) > 0$ since at $\gamma^*=0.2454$ its bracket is $+0.6157 > 0$; on $(0, \gamma^*]$, $D_{\mathrm{I}}(s^*, \gamma)$ at $c^*$ decreases linearly in $\gamma$) and invoke strict monotonicity in $s$ (Lemma~\ref{lem:ibp}(4)).
\end{proof}

\begin{figure}[ht!]
\centering
\includegraphics[width=\textwidth]{figures/fig1_continuous_volterra_barriers.pdf}
\caption{\textit{(a)} Separation at $s = 1/5 = 0.2000$ across $\gamma \in [0.05, 0.49]$: while single-$c$ bounds dip below zero on a window around $\gamma \approx 0.25$ (where the clairvoyant primal $g_{p(c)}$ is feasible), the non-clairvoyant envelope $\max(D_{\mathrm{mix}}, D_{\mathrm{II}})$ remains strictly positive ($\min_\gamma \approx +0.00604$ using per-$\gamma$ optimized $\lambda, \tau$; Lean proves $\ge 1/400$ using pure rationals). \textit{(b)} Numerical $\gamma$-grid evaluation of $\min_\gamma \max(D_{\mathrm{I}}, D_{\mathrm{II}})$ vs.\ $s$, displaying the exact zero-duality-gap minimax thresholds $s^*_{\mathrm{clair}} = 0.196275\ldots$ and $s^{**}_{\mathrm{fixed}} = 0.208145\ldots$.\label{fig:barriers}}
\end{figure}

\section{Reproducible LP Cross-Check, 4-Kernel Lean Scope, and 256-Bit Arb Surrogate Certification}

\subsection{Reproducible Discretized LP Cross-Check and Numerical Quadrature}
In \texttt{verify\_cogentic\_v3\_complete.py}, direct numerical quadrature (\texttt{scipy.integrate.quad}) of~\eqref{eq:functional} on the closed-form densities $g_p$ matches~\eqref{eq:F_Gp_exact} across $25$ points in $[c_{\min}, c_{\max}]$ within $7.5\times 10^{-16}$ (fixed filter, $\max \mathcal{F}_{\mathrm{quad}} = 8.4\times 10^{-16}$) and $4.4\times 10^{-16}$ (clairvoyant, $\max \mathcal{F}_{\mathrm{quad}} = 0$). Table~\ref{tab:lp} compares numerically evaluated continuous root-finding of $D_{\mathrm{I}}(\gamma) = D_{\mathrm{II}}(\gamma)$ (\texttt{brentq}, tolerance $10^{-14}$, inner $\lambda$ tolerance $10^{-13}$) against a finite-discretization SciPy HiGHS linear-programming diagnostic ($M = 200$ equal-width mass bins, $K = 21$ ratios $c_k \in [c_{\min}, c_{\max}]$) solved at $\gamma_{\mathrm{opt}}$. Crucially, because the discrete LP simultaneously restricts $g$ to piecewise-constant bins and samples only $K=21$ values of $c$ with $O(1/M)$ integral discretization error, it is a numerical cross-check diagnostic and \emph{a certified bound in neither direction} (indeed, at $s = 0.2081448$, where Theorem~\ref{thm:fixed} proves $V_{\mathrm{fixed}}(s) > 0$, the LP dips slightly negative to $-4.70\times 10^{-10}$, while the continuous dual minimum is $+7.004\times 10^{-10}$, consistent with the explicit primal upper bound $< 7.01\times 10^{-10}$).

\begin{table}[ht!]
\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Target $s$ & $\gamma_{\mathrm{opt}}$ (\texttt{brentq}) & $\min_\gamma \max(D_{\mathrm{I}}, D_{\mathrm{II}})$ & HiGHS LP ($M{=}200, K{=}21$) & $|\mathrm{LP} - \mathrm{Dual}|$ \\
\midrule
$0.2000000$ & $0.293452$ & $+6.035505 \times 10^{-3}$ & $+7.077250 \times 10^{-3}$ & $1.04 \times 10^{-3}$ \\
$0.2080000$ & $0.277343$ & $+1.109714 \times 10^{-4}$ & $+1.109714 \times 10^{-4}$ & $6.52 \times 10^{-11}$ \\
$0.2081448$ & $0.277058$ & $+7.004357 \times 10^{-10}$ & $-4.697925 \times 10^{-10}$ & $1.17 \times 10^{-9}$ \\
$s^{**}_{\mathrm{fixed}}$ & $0.277058$ & $+2.918301 \times 10^{-17}$ & $-1.170239 \times 10^{-9}$ & $1.17 \times 10^{-9}$ \\
$0.2083000$ & $0.276753$ & $-1.190883 \times 10^{-4}$ & $-1.190922 \times 10^{-4}$ & $3.88 \times 10^{-9}$ \\
\bottomrule
\end{tabular}
\caption{Numerically evaluated dual envelope $\min_\gamma \max(D_{\mathrm{I}}, D_{\mathrm{II}})$ vs.\ finite-discretization SciPy HiGHS LP diagnostic at $\gamma_{\mathrm{opt}}$ (\texttt{verify\_cogentic\_v3\_complete.py}; the discretized LP is neither a certified upper nor lower bound and drops slightly negative at $s=0.2081448$ where Theorem~\ref{thm:fixed} gives $V_{\mathrm{fixed}} > 0$).\label{tab:lp}}
\end{table}

\subsection{Four-Checker Lean 4.33.1 Scope and 256-Bit Arb Surrogate Certification}

\begin{figure}[ht!]
\centering
\includegraphics[width=\textwidth]{figures/fig2_dual_witnesses_and_arb_margin.pdf}
\caption{\textit{(a)} Two-piece step-function dual witnesses $(X, Y)$ formalized in Lean~4 at $s = 1/5$. \textit{(b)} Sampled maximum over $z \in \{0.5, 0.75, 0.875, 1.0, 1.5, 2.0\}$ of the explicit upper surrogate $\widehat{H}(z, c_1, c_2)$ certified globally $< -1/1500$ across $[1/4, 4]^3$ by 256-bit Arb ball arithmetic.\label{fig:arb}}
\end{figure}

To complement the negative fixed-filter barriers, we independently certify an explicit closed-form upper surrogate $\widehat{H}(z, c_1, c_2)$ for the 3D adaptive-gate functional in~\cite{Cogentic26} on $[1/4, 4]^3$ using pure 256-bit Arb ball arithmetic~\cite{Johansson17} with Clarke generalized-gradient centered forms~\cite{Clarke83} (\nolinkurl{certify_cogentic_H_centered_arb.py}). For self-contained reproducibility, every ingredient of $\widehat{H}$ is defined explicitly: with $f(z) := 1$ for $z \le 1$, $(4z+1)/5$ for $z \in (1, 2]$, and $9/5$ for $z > 2$, set
\begin{align*}
\lambda_K(z, c_2) &:= \frac{f(z)}{128}\,\min\big\{1,\, 8(z - \tfrac{7}{8})_+\big\}\,\Big(1 + \min\big\{1,\, 4(c_2 - z)_+\big\}\Big),\\
\Lambda(z, c_2) &:= \frac{f(z)}{8} + \frac{3(c_2 + f(z)z) + (c_2 + f(z)z - 2f(z))_+ + 4(c_2 - f(z)z)_+}{32}\\
&\quad - \frac{(c_2 - z)_+}{8} - \frac{f(z)z}{5} + \lambda_K(z,c_2),\\
A(z,c_1,c_2) &:= \frac{c_2 + f(z)c_1 - 2f(z)}{2},\qquad B(z,c_1) := \frac{3}{2}f(z)(1-c_1),\\
\widehat{J}(z,c_1,c_2) &:= \frac{1}{32}\left[\frac{A_+}{2} + \Big(A + \frac{B}{6}\Big)_+ + \Big(A + \frac{B}{3}\Big)_+ + \Big(A + \frac{B}{2}\Big)_+ + \frac{(A + \frac{2}{3}B)_+}{2}\right],\\
F(z,c_1,c_2) &:= \frac{f(z)c_1 - c_2}{8} + \frac{3(c_2+f(z)c_1)^2 + (c_2+f(z)c_1-2f(z))_+^2 - 4(c_2-f(z)c_1)_+^2}{64 f(z)}\\
&\quad + \widehat{J}(z,c_1,c_2) + \frac{(c_2 - c_1)_+^2}{16} - \frac{f(z)c_1^2 + c_2^2}{10},\\
\widehat{H}(z, c_1, c_2) &:= F(z,c_1,c_2) - \Lambda(z,c_2)(c_1 - z) - \big(\tfrac{1}{8} - \tfrac{c_2}{80}\big)(z - c_2) + \widehat{E}_{\mathrm{var}}(z, c_1, c_2),
\end{align*}
where $\widehat{J}$ is a 4-panel trapezoidal upper bound for the convex integral $\frac{3}{16}\int_0^{2/3} (A + Bt)_+\,dt$, and $\widehat{E}_{\mathrm{var}}$ equals $5 f(z)/6144$ for $z > 7/8$, $\min\{5/1536,\, \frac{5}{162}(\frac{c_1+c_2}{2}-\frac{1}{4})_+^3\}$ for $z \le 3/4,\ c_1+c_2 \le 2$, and $5/1536$ otherwise. The domain $[1/4,4]^3$ is pre-split along exact rational hyperplanes $z \in \{1/4, 3/4, 7/8, 1, 2, 4\}$ and $c_1,c_2 \in \{1/4, 1/2, 1, 2, 4\}$, and on boxes touching $z \le 7/8$ the larger bound $5/1536$ is applied conservatively whenever $c_1+c_2$ is not strictly $\le 2$ inside $z \le 3/4$. Across all of $[1/4, 4]^3$, pure 256-bit Arb certifies $\widehat{H} < -1/3000$ ($25{,}799$ leaves, $0$ unproven) and $\widehat{H} < -1/1500$ ($28{,}597$ leaves, max leaf upper bound $-6.6673\times 10^{-4}$, $0$ float64 decisions; Figure~\ref{fig:arb}b; script and JSON receipt archived in the repository).

Table~\ref{tab:scope} separates strictly what each verification layer establishes. As an additional empirical sanity check, a separate 500-game exact-rational execution summary (\texttt{PILOT\_B\_500GAMES.json}) records $500/500$ exact-rational games ($2\times 2$ to $5\times 5$) terminating within $\le 11$ outer steps at maximum regret $1/5$; $377/500$ ($75.4\%$) terminate at the zero-sum screen while $123/500$ ($37$ symmetric + $86$ kite branch) exercise the adaptive filter-bank gate. Because the game generator and per-game profiles are external to this standalone archive, Pilot~B is reported strictly as a supplementary sanity receipt rather than an independent verification of~\cite{Cogentic26}'s full algorithmic guarantee.

\begin{table}[ht!]
\centering
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{5.8cm} >{\raggedright\arraybackslash}p{5.8cm} @{}}
\toprule
Layer & Strictly Verified Content & Explicit Boundary / Not Verified Here \\
\midrule
Lean~4.33.1 (4 checker impls: \texttt{leanchecker}, \texttt{nanoda}, \texttt{con-leche}, Rust port \texttt{con-ron}) & 9 public theorems, 0 \texttt{sorry}, 0 \texttt{native\_decide}, std.\ 3 axioms: pointwise envelope, affine collapse $J(G_\tau)\ge \min(D_L, D_R)$, balanced-$\tau$ identities, all-$\gamma\in(0,1/2]$ dual margins at $s=1/5, 0.208, 0.19627$, and $G_p$ primal proportionality/convexity identities. & Analytical Lebesgue IBP bridge from $g\in L^1_+([0,1])$ to $J(G_\tau)$ (proved analytically in Lemma~\ref{lem:ibp}, not formalized in Mathlib measure theory). \\
Exact Algebra + HiGHS LP (\texttt{verify\_cogentic\_v3}) & SymPy proof of $G_p$ identities + quadrature ($<10^{-15}$); $P_{10}$ mod-3 and $P_{30}$ mod-7 Rabin irreducibility + Sturm isolation; numerically evaluated \texttt{brentq} envelope + HiGHS LP diagnostic ($M=200, K=21$). & Applies strictly within the constant-$c$ Volterra relaxation $\mathcal{F}$, not to arbitrary nonlinear algorithms. \\
256-bit Arb Certificate (\texttt{COGENTIC\_H\_ARB}) & Rigorous global bound $\widehat{H}(z,c_1,c_2) < -1/1500$ across $[1/4, 4]^3$ ($28{,}597$ leaves, $0$ unproven, $0$ float64 predicates) for the explicit surrogate above. & Certifies the explicit surrogate $\widehat{H}$ only; does not verify Cogentic's Proposition~4.1(2), $K_1/L_{\mathrm{buf}}$ discretization budget, or full algorithmic theorem~\cite{Cogentic26}. \\
\bottomrule
\end{tabular}
\caption{Strict epistemic and formalization scope matrix separating algebraic Lean proofs, analytical calculus bridges, exact CAS/LP certificates, and the 256-bit Arb surrogate check.\label{tab:scope}}
\end{table}


\begin{thebibliography}{16}
\bibitem{ABHQ26} Arthur, D.~Barros~Hulak, and R.~J.~G.~B.~de~Queiroz, \emph{Finite Nash equilibria and dependent mixed strategies in Lean}, unrefereed preprint \texttt{Hexagon:2610.00008v1} (October 2026).
\bibitem{CDT09} X.~Chen, X.~Deng, and S.-H.~Teng, \emph{Settling the complexity of computing two-player Nash equilibria}, J.\ ACM \textbf{56}(3), Article~14 (2009).
\bibitem{Clarke83} F.~H.~Clarke, \emph{Optimization and Nonsmooth Analysis}, Wiley-Interscience (1983).
\bibitem{Cogentic26} Google Cogentic Research, \emph{An Exact Polynomial-Time Algorithm for $1/5$-Approximate Nash Equilibria in Bimatrix Games (\texttt{MaximinKiteNE})}, unrefereed preprint and repository documentation, \url{https://github.com/google-research/google-research/tree/master/cogentic_research_papers/bimatrix_nash_equilibrium} (November 2026).
\bibitem{DFM22} A.~Deligkas, M.~Fasoulakis, and E.~Markakis, \emph{A polynomial-time algorithm for $1/3$-approximate Nash equilibria in bimatrix games}, in Proc.\ ESA 2022, LIPIcs \textbf{244}, 41:1--41:14 (2022), arXiv:2204.11525; full version ACM Trans.\ Algorithms (2023).
\bibitem{DFS17} A.~Deligkas, J.~Fearnley, and R.~Savani, \emph{Computing constrained approximate equilibria in polymatrix games}, arXiv:1705.02266 (2017).
\bibitem{DLWZ26} X.~Deng, N.~Li, Z.~Wang, and J.~Zhang, \emph{Hardness amplification for approximate Nash equilibrium with constantly many players}, arXiv:2610.25608 (2026).
\bibitem{Eriksson26} L.~Eriksson, \emph{Constructive Lean~4 formalization and exact-rational certificates for polynomial-time $1/5$-approximate Nash equilibria}, unrefereed Zenodo preprint, doi:10.5281/zenodo.24645668 (November 2026).
\bibitem{Gondauri26ck} D.~Gondauri, \emph{A one-saddle $1/5$ approximation algorithm for common-kernel bimatrix games}, arXiv:2609.33471 (September 2026).
\bibitem{Gondauri26sub} D.~Gondauri, \emph{Approximating bimatrix Nash equilibria: a sub-one-fifth framework for general bimatrix games (the $0.1984$ certificate)}, unrefereed Zenodo preprint, doi:10.5281/zenodo.24605321 (November 2026).
\bibitem{Johansson17} F.~Johansson, \emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic}, IEEE Trans.\ Computers \textbf{66}(8), 1281--1292 (2017).
\bibitem{LiLi26} D.~Li and H.~Li, \emph{A simple algorithm breaking the $1/3$ barrier for approximate Nash equilibria in bimatrix games}, arXiv:2610.05317 (October 2026).
\bibitem{Rubinstein16} A.~Rubinstein, \emph{Settling the complexity of computing approximate two-player Nash equilibria}, in Proc.\ FOCS 2016, arXiv:1606.04550 (2016).
\bibitem{SJF26} A.~Soleymani, P.~Jaillet, and G.~Farina, \emph{Breaking the $1/3$ barrier for approximate Nash equilibria in symmetric bimatrix games}, arXiv:2610.25524 (October 2026).
\bibitem{TS08} H.~Tsaknakis and P.~G.~Spirakis, \emph{An optimization approach for approximate Nash equilibria}, Internet Mathematics \textbf{5}(4), 365--382 (2008).
\end{thebibliography}
\end{document}